\documentclass[11pt]{amsart}

\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{placeins}
\usepackage{hyperref}

\usepackage[margin=1in]{geometry}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\DeclareMathOperator{\SR}{SR}
\DeclareMathOperator{\PR}{PR}
\DeclareMathOperator{\CR}{CR}
\DeclareMathOperator{\MRk}{MR}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\crk}{crk}
\DeclareMathOperator{\ncrk}{ncrk}

\DeclareMathOperator{\Mat}{Mat}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\GL}{GL}

\newcommand{\cM}{\mathcal{M}}

\title[Two-Sided Coupling and Polynomial Defects Below \texorpdfstring{$2r$}{2r}]{Simultaneous Two-Sided Coupling and Improved Polynomial Defects\\ Below \texorpdfstring{$2r$}{2r} for Non-Commutative Rank, Slice Rank, and Partition Rank}

\author{Tejasvi Singh Tomar}

\date{December 2026}

\begin{document}

\begin{abstract}
Every linear space of matrices $L$ of commutative rank $r$ has non-commutative rank at most $2r$, while the exterior-multiplication spaces of Derksen and Makam show that the maximum non-commutative rank $M(r)$ can reach $2r - O(r/\log r)$. Earlier work established the first polynomial defect below $2r$, proving $M(r) \le 2r - c(\alpha)\, r^\alpha$ for every $\alpha < \log_2(6/5) \approx 0.2630$ and explicitly $M(r) \le 2r - \frac{3}{4}\, r^{1/4}$. Over an arbitrary field $F$, we introduce a simultaneous canonical form that couples the two off-diagonal blocks $Q$ and $R$ of a rank-$r$ decomposition through a shared submatrix $R_{Q, 1}$ appearing with opposite signs inside $Q$ and $R$. Applying the compression inequality of~\cite{Tom26f} symmetrically to $Q^T$ and $R$, we give a short, self-contained proof that $M(r) \le 2r - c(\alpha)\, r^\alpha$ for every $\alpha < \alpha_1^* \approx 0.3543$, with the concrete bound $M(r), \SR_F(T) \le 2r - \frac{3}{4}\, r^{1/3}$ for all $r \ge 1$. Combining this two-sided coupling with the Schur-complement compression bound of~\cite{Tom26g} on $Q$ and on a block of $Q^T$ obtained from a minimal compression of $R_{Q, 1}$ improves the critical exponent from $\log_2(6/5) \approx 0.2630$ to $\alpha_2^* \approx 0.3948$, yielding explicit bounds $M(r), \SR_F(T) \le 2r - \frac{2}{3}\, r^{3/8}$ and $M(r), \SR_F(T) \le 2r - \frac{1}{2}\, r^{39/100}$ for every $r \ge 1$. For degree-$d$ multilinear matrix pencils ($d \ge 2$) over an infinite field, this sharpens the multilinear partition-rank upper bound to $4r - \frac{2}{3}\, r^{3/8}$ when $d = 2$ and $2^d r - \frac{2}{3}\, d\, r^{3/8}$ when $d \ge 3$ (and likewise with $\frac{1}{2}\, r^{39/100}$).
\end{abstract}

\maketitle

\section{Introduction and Main Results}

Understanding how large the non-commutative rank of a linear matrix space can be relative to its commutative rank is a central structural question surrounding Edmonds' problem on symbolic matrix rank~\cite{FR04,DM18}. Through the correspondence between an order-$3$ tensor and its pencil of matrix slices, upper bounds on non-commutative rank also govern the worst-case slice rank of order-$3$ tensors and, by induction on degree, the partition rank of multilinear matrix pencils~\cite{MZ26,Tom26c}.

Let $F$ be an arbitrary field with algebraic closure $\overline{F}$. For a linear subspace $L \subseteq \Mat_{c_1 \times b_1}(F)$, its \emph{commutative rank} $\crk(L)$ is the maximum rank of a matrix in $L_{\overline{F}} := L \otimes_F \overline{F}$, and its \emph{non-commutative rank} $\ncrk_F(L)$ equals the minimum sum $p + q$ of a $(p, q)$-compression of $L_{\overline{F}}$, i.e., a $(c_1 - p) \times (b_1 - q)$ zero block in adapted bases of $\overline{F}^{c_1}$ and $\overline{F}^{b_1}$~\cite[Theorem~1]{FR04}. Because minimal compression size is invariant under arbitrary field extensions~\cite[Lemma~2.1]{Tom26c}, we have $\ncrk_F(L) = \ncrk_{\overline{F}}(L_{\overline{F}})$, which we denote by $\ncrk(L)$. Set
\begin{gather*}
  M_{\overline{F}}(r) := \max_{\substack{L \subseteq \Mat_{c_1 \times b_1}(\overline{F}) \\ \crk(L) = r}} \ncrk_{\overline{F}}(L), \qquad
  M_F(r) := \max_{\substack{L \subseteq \Mat_{c_1 \times b_1}(F) \\ \crk(L) = r}} \ncrk_F(L), \\
  \Delta_{\overline{F}}(r) := 2 r - M_{\overline{F}}(r) \quad (r \ge 1).
\end{gather*}
Then $M_F(r) \le M_{\overline{F}}(r)$ for every field $F$ and every integer $r \ge 0$. Throughout the paper we write $M(r) := M_{\overline{F}}(r)$ and $\Delta(r) := \Delta_{\overline{F}}(r)$; every upper bound proved on $M(r)$ immediately holds for $\ncrk_F(L)$ and $M_F(r)$ over an arbitrary field $F$, of any characteristic and cardinality.

By classical results of Flanders, Fortin--Reutenauer, and Derksen--Makam~\cite{Fla62,FR04,DM18}, $r \le M(r) \le 2r - 1$ for all $r \ge 1$, while the exterior-multiplication spaces $X(p, 2p + 1)$ achieve $\crk = r = \binom{2p}{p}$ and $\ncrk = \binom{2p + 1}{p} = 2r - \frac{1}{p + 1}\binom{2p}{p}$, giving $\Delta(r) = O(r / \log r)$ along an infinite sequence of ranks~\cite{DM18}. In the opposite direction, earlier work~\cite{Tom26c} obtained logarithmic and iterated-logarithm lower bounds on $\Delta(r)$, subsequent work~\cite{Tom26d,Tom26f} determined exact values through $r = 13$ and sharpened the doubling recursion to $H_{17}^*$, and~\cite[Theorem~1.1]{Tom26g} established the first polynomial defect below $2r$: for every $0 < \alpha < \log_2(6/5) \approx 0.2630$, there is an explicit constant $c(\alpha) > 0$ such that $M(r) \le 2r - c(\alpha)\, r^\alpha$ for all $r \ge 1$, in particular $M(r) \le 2r - \frac{3}{4}\, r^{1/4}$. That work left open~\cite[Open Question~(1)]{Tom26g} whether coupling the two off-diagonal blocks $Q$ and $R$ of a rank-$r$ decomposition could improve the polynomial exponent beyond $\frac{1}{3}$.

We answer that question affirmatively. Previous arguments decomposed a counterexample $L$ around a rank-$r$ matrix into blocks $Q$ and $R$ satisfying $R Q \equiv 0$, selected the smaller block $Q$, and discarded $R$ once a single slack parameter had been extracted. Here we pick a single element $B_0 \in L$ achieving the generic ranks of $Q$ and $R$ simultaneously. Direct polarization of $R Q \equiv 0$ around $B_0$ then places $Q$ and $R$ in a simultaneous canonical form (Lemma~\ref{lem:twosided-form}) in which the same $r_R \times r_Q$ block $R_{Q, 1}$ sits in $Q$ as its lower-left block and, negated, in $R$ as its upper-left block. Consequently, any minimal compression of $R_{Q, 1}$ faces two opposite compression inequalities from~\cite[Lemma~3.1(1)]{Tom26f}, one inside $Q^T$ and one inside $R$. This alone breaks the cube-root barrier (Theorem~\ref{thm:cube-root}); combining it with~\cite[Proposition~2.2]{Tom26g} gives Theorem~\ref{thm:coupled-3948}.

\subsection{Main results}

As in~\cite{MZ26,Tom26c,Tom26g}, for an order-$3$ tensor $T \in F^{n_1 \times n_2 \times n_3}$ we write $\SR_F(T)$ for its slice rank over $F$, and for an $\cM_d$-matrix $M(x_1, \dots, x_d)$ of multilinear degree $d \ge 1$ over $F$ we write $\CR(M)$, $\MRk_F(M)$, and $\PR_F(M)$ for its commutative rank, maximum evaluation rank over $F$, and multilinear partition rank.

\begin{theorem}\label{thm:cube-root}
Set $x := 2^{-\alpha}$ and let $\alpha_1^* \approx 0.354366 > \frac{1}{3}$ be the unique positive root of
\[
  f_1(\alpha) := \left(\frac{1 - x}{x}\right)^{\!1/\alpha} + \left(\frac{2 - x - x^2}{x^2}\right)^{\!1/\alpha} = 1.
\]
Let $F$ be an arbitrary field.
\begin{enumerate}[label=(\arabic*)]
  \item For every real number $0 < \alpha < \alpha_1^*$, there exists an explicit constant $c(\alpha) \in (0, 1]$ such that for every integer $r \ge 1$, every linear matrix space $L \subseteq \Mat_{c_1 \times b_1}(F)$ with $\crk(L) = r$ satisfies
  \[
    \ncrk_F(L) \le 2r - c(\alpha)\, r^\alpha,
  \]
  and every order-$3$ tensor $T \in F^{n_1 \times n_2 \times n_3}$ whose slice-matrix pencil $M(x) := \sum_{i = 1}^{n_1} x_i T_{i, \cdot, \cdot}$ has commutative rank $r := \max_{x \in \overline{F}^{n_1}} \rank M(x) \ge 1$ satisfies
  \[
    \SR_F(T) \le 2r - c(\alpha)\, r^\alpha.
  \]
  \item Using only the base bounds of~\cite[Theorem~1.2(1)--(2)]{Tom26c}, for every integer $r \ge 1$,
  \[
    M(r),\; \SR_F(T) \le 2r - \frac{3}{4}\, r^{1/3}.
  \]
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:cube-root} uses neither the formal Laurent-series rank lemma nor the Schur-complement compression bound of~\cite{Tom26g}; its explicit cube-root bound starts its induction at $R_0 = 128$ using only the small-rank values and logarithmic slope $\frac{1}{3} \log_2 r$ of~\cite{Tom26c}. Theorem~\ref{thm:coupled-3948} invokes~\cite[Proposition~2.2]{Tom26g} twice: first to cap the imbalance $2 r_R - r$ on $Q$, and then on a block of $Q^T$ obtained from a suitably chosen minimal compression of $R_{Q, 1}$.

\begin{theorem}\label{thm:coupled-3948}
Let $F$ be an arbitrary field, and set $x := 2^{-\alpha}$ and $t_{\mathrm{eff}}(\alpha) := (5 - x - 6 x^2) / 5$.
\begin{enumerate}[label=(\arabic*)]
  \item On $(\log_2(6/5), \frac{1}{2})$, both $1 - x^2 - t_{\mathrm{eff}}(\alpha)$ and $1 - x^2 + t_{\mathrm{eff}}(\alpha)$ are strictly positive, and the equation
  \[
    f_{2A}(\alpha) := \bigl(1 - x^2 - t_{\mathrm{eff}}(\alpha)\bigr)^{1/\alpha} + \bigl(1 - x^2 + t_{\mathrm{eff}}(\alpha)\bigr)^{1/\alpha} = \frac{1}{4}
  \]
  has a unique root $\alpha_{2A}^* \approx 0.384359 > \frac{3}{8}$. For every $0 < \alpha < \alpha_{2A}^*$, there exists an explicit constant $c(\alpha) \in (0, 1]$ such that $M(r), \SR_F(T) \le 2r - c(\alpha)\, r^\alpha$ for all $r \ge 1$. In particular, for every integer $r \ge 1$,
  \[
    M(r),\; \SR_F(T) \le 2r - \frac{2}{3}\, r^{3/8}.
  \]
  \item Let $\alpha_{\mathrm{vlo0}} \approx 0.396049$ be the unique root in $(\log_2(11/10), \frac{1}{2})$ of $(1 - x^2 + t_{\mathrm{eff}}(\alpha))^{1/\alpha} = \frac{1}{4}$. On $(\frac{1}{3}, \alpha_{\mathrm{vlo0}})$, the equation
  \[
    \left(\frac{1}{4} - \bigl(1 - x^2 + t_{\mathrm{eff}}(\alpha)\bigr)^{1/\alpha}\right)^{\!\alpha} = 3(1 - x)(1 - x^2) + (1 - 3x)\, t_{\mathrm{eff}}(\alpha)
  \]
  has a unique root $\alpha_2^* \approx 0.394886 > \frac{39}{100}$. For every $0 < \alpha < \alpha_2^*$, there exists an explicit constant $c(\alpha) \in (0, 1]$ such that $M(r), \SR_F(T) \le 2r - c(\alpha)\, r^\alpha$ for all $r \ge 1$. Moreover, for every integer $r \ge 1$,
  \[
    M(r),\; \SR_F(T) \le 2r - \frac{1}{2}\, r^{39/100}.
  \]
  \item For every $0 < \alpha < \alpha_2^*$ and every integer $r \ge 2$, the defect function
  \[
    \delta_M(r) := 2r - \max_{\substack{x, y \ge 0 \\ x + y \le r}} \Bigl(\min\bigl(r, M(x)\bigr) + \min\bigl(r, M(y)\bigr)\Bigr)
  \]
  of~\cite[Theorem~1.3(2)]{Tom26c} satisfies $\delta_M(r) \ge c(\alpha)\, r^\alpha$. Consequently, for every degree $d \ge 2$ and every $\cM_d$-matrix $M(x_1, \dots, x_d)$ over $F$ with commutative rank $r := \CR(M) \ge 2$ (assuming either that $F$ is infinite or that $F$ is finite with $\MRk_F(M) = r$),
  \[
    \PR_F(M) \le 4r - \frac{2}{3}\, r^{3/8} \quad (d = 2), \qquad
    \PR_F(M) \le 2^d r - \frac{2}{3}\, d\, r^{3/8} \quad (d \ge 3),
  \]
  and likewise $\PR_F(M) \le 4r - \frac{1}{2}\, r^{39/100}$ when $d = 2$ and $\PR_F(M) \le 2^d r - \frac{1}{2}\, d\, r^{39/100}$ when $d \ge 3$.
\end{enumerate}
\end{theorem}

\emph{Proof overview.}
Section~\ref{sec:twosided} establishes Lemma~\ref{lem:twosided-form}. Given a rank-$r$ decomposition of $L$ into blocks $Q$ and $R$ of commutative ranks $r_Q$ and $r_R$, the loci where $Q$ and $R$ attain their maximum ranks are nonempty Zariski-open subsets of $L$, so they share an element $B_0$. A two-stage conjugation of the first $r$ coordinates then brings $Q(B_0)$ and $R(B_0)$ simultaneously into diagonal block form. Polarizing $R Q \equiv 0$ at $B_0 + B$ gives the shared block $R_{Q, 1}$ described above and forces the remaining blocks outside the two identity blocks to vanish.

Sections~\ref{sec:cuberoot} and~\ref{sec:coupled} apply Lemma~\ref{lem:twosided-form} by strong induction on $r$ with target defect $c\, r^\alpha$. In Section~\ref{sec:cuberoot}, the two opposite compression inequalities on $R_{Q, 1}$ bound the defects of its two off-diagonal subblocks. Summing the resulting rank bounds contradicts the covering lower bound on $\ncrk(R_{Q, 1})$ for every $\alpha < \alpha_1^*$. In Section~\ref{sec:coupled}, the Schur-complement bound of~\cite{Tom26g} on $Q$ restricts the rank imbalance $2 r_R - r$, which already gives Theorem~\ref{thm:coupled-3948}(1). Finally, we choose a minimal compression of $R_{Q, 1}$ with as many covered columns as possible. Then pure column compression is unique for the transpose of its upper-left block. Lifting compressions of that block back into $\widetilde{Q}^T$ keeps $\widetilde{Q}(B_0) = \diag(I_{r_Q}, 0)$ fixed and keeps the $\epsilon$ rows of $R_{Q, 2}$. Applying~\cite[Proposition~2.2]{Tom26g} then yields an inequality in $v$ whose left side is strictly concave, so it suffices to check the two endpoints of the admissible interval; this proves Theorem~\ref{thm:coupled-3948}(2). All proofs are purely algebraic and do not rely on computation; an ancillary Python script in the archival package independently checks finite-field test instances of Lemma~\ref{lem:twosided-form} and the Section~\ref{sec:coupled} lift, the high-precision threshold inequalities of Theorems~\ref{thm:cube-root} and~\ref{thm:coupled-3948}, and Table~\ref{tab:defects}.

\section{Simultaneous Two-Sided Canonical Form}\label{sec:twosided}

All later arguments rest on the following normal form.

\begin{lemma}\label{lem:twosided-form}
Let $L \subseteq \Mat_{c_1 \times b_1}(\overline{F})$ be a linear matrix space with $r := \crk(L) \ge 1$ and $b_1, c_1 > r$, decomposed around a rank-$r$ element $A = \diag(I_r, 0) \in L$ as
\[
  B = \begin{pmatrix} P(B) & Q(B) \\ R(B) & 0 \end{pmatrix} \qquad (B \in L),
\]
with $r_Q := \crk(Q) \ge 1$ and $r_R := \crk(R) \ge 1$. Set $\epsilon := r - r_Q - r_R \ge 0$. Then:
\begin{enumerate}[label=(\arabic*)]
  \item There exists $B_0 \in L$ simultaneously attaining $\rank Q(B_0) = r_Q$ and $\rank R(B_0) = r_R$.
  \item For any such $B_0$, there exist $U \in \GL_r(\overline{F})$, $V_Q \in \GL_{b_1 - r}(\overline{F})$, and $W_R \in \GL_{c_1 - r}(\overline{F})$ such that, with respect to the coordinate partition $\{1, \dots, r\} = V_1 \sqcup V_2 \sqcup V_3$ of sizes $(r_Q, r_R, \epsilon)$,
  \[
    U Q(B_0) V_Q = \begin{pmatrix} I_{r_Q} & 0 \\ 0 & 0 \\ 0 & 0 \end{pmatrix}, \qquad
    W_R R(B_0) U^{-1} = \begin{pmatrix} 0 & I_{r_R} & 0 \\ 0 & 0 & 0 \end{pmatrix},
  \]
  and for every $B \in L$,
  \[
    U Q(B) V_Q = \begin{pmatrix} P_Q(B) & Q_Q(B) \\ R_{Q, 1}(B) & 0 \\ R_{Q, 2}(B) & 0 \end{pmatrix}, \qquad
    W_R R(B) U^{-1} = \begin{pmatrix} -R_{Q, 1}(B) & R_{11}(B) & R_{12}(B) \\ 0 & R_{21}(B) & 0 \end{pmatrix},
  \]
  where $R_{Q, 1}(B)$ has size $r_R \times r_Q$, $R_{Q, 2}(B)$ has size $\epsilon \times r_Q$, $Q_Q(B)$ has size $r_Q \times (b_1 - r - r_Q)$, $R_{12}(B)$ has size $r_R \times \epsilon$, and $R_{21}(B)$ has size $(c_1 - r - r_R) \times r_R$. In the boundary cases $b_1 - r = r_Q$ or $c_1 - r = r_R$, the block $Q_Q$ has $0$ columns or $R_{21}$ has $0$ rows, respectively.
  \item Every $B \in L$ satisfies $R_{Q, 1}(B)\, Q_Q(B) = 0$, $R_{Q, 2}(B)\, Q_Q(B) = 0$, $R_{21}(B)\, R_{Q, 1}(B) = 0$, and $R_{21}(B)\, R_{12}(B) = 0$ (vacuously when $Q_Q$ or $R_{21}$ is empty).
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Over the infinite field $\overline{F}$, the sets $U_Q := \{B \in L : \rank Q(B) = r_Q\}$ and $U_R := \{B \in L : \rank R(B) = r_R\}$ are nonempty Zariski-open subsets of the affine space $L$, defined respectively by the nonvanishing of at least one $r_Q \times r_Q$ minor of $Q$ and at least one $r_R \times r_R$ minor of $R$. Since $L$ is irreducible over $\overline{F}$, the intersection $U_Q \cap U_R$ is nonempty.

(2) Fix $B_0 \in U_Q \cap U_R$. For every $X \in L$, the Schur complement $-R(X)(t I_r + P(X))^{-1} Q(X)$ of $t I_r + P(X)$ in $t A + X$ vanishes identically in $\overline{F}((t^{-1}))$ because $\crk(L) = r$. Its $t^{-1}$-coefficient is $-R(X) Q(X)$, so $R(X) Q(X) = 0$ for every $X \in L$.

First choose $U_1 \in \GL_r(\overline{F})$ and $V_Q \in \GL_{b_1 - r}(\overline{F})$ such that $U_1 Q(B_0) V_Q = \bigl(\begin{smallmatrix} I_{r_Q} & 0 \\ 0 & 0 \end{smallmatrix}\bigr)$, and write $R(B_0) U_1^{-1} = (R_{\mathrm{top}}(B_0) \mid M_0)$ with column widths $r_Q$ and $r - r_Q$. From $0 = R(B_0) Q(B_0) = (R(B_0) U_1^{-1})(U_1 Q(B_0) V_Q) V_Q^{-1}$, the first $r_Q$ columns of $R(B_0) U_1^{-1}$ vanish: $R_{\mathrm{top}}(B_0) = 0$. Hence $\rank(M_0) = \rank(R(B_0)) = r_R$; in particular $r - r_Q \ge r_R$, confirming $\epsilon = r - r_Q - r_R \ge 0$.

Next choose $W_R \in \GL_{c_1 - r}(\overline{F})$ and $U_2 \in \GL_{r - r_Q}(\overline{F})$ such that $W_R M_0 U_2^{-1} = \bigl(\begin{smallmatrix} I_{r_R} & 0 \\ 0 & 0 \end{smallmatrix}\bigr)$ (row sizes $r_R$ and $c_1 - r - r_R$; column sizes $r_R$ and $\epsilon$), and put $U := \diag(I_{r_Q}, U_2)\, U_1 \in \GL_r(\overline{F})$. Then
\[
  U Q(B_0) V_Q = \begin{pmatrix} I_{r_Q} & 0 \\ 0 & 0 \\ 0 & 0 \end{pmatrix}, \qquad
  W_R R(B_0) U^{-1} = W_R (0 \mid M_0) \diag(I_{r_Q}, U_2^{-1}) = \begin{pmatrix} 0 & I_{r_R} & 0 \\ 0 & 0 & 0 \end{pmatrix}.
\]
Set $\widetilde{Q}(B) := U Q(B) V_Q$ and $\widetilde{R}(B) := W_R R(B) U^{-1}$, which corresponds to an admissible basis change on $L$ leaving $A = \diag(I_r, 0)$ fixed. Because $\crk(\widetilde{Q}) = r_Q < r$ and $\widetilde{Q}(B_0) = \diag(I_{r_Q}, 0)$,~\cite[Lemma~3.1(1)]{Tom26c} forces the bottom-right $(r - r_Q) \times (b_1 - r - r_Q)$ block of $\widetilde{Q}(B)$ to vanish identically for every $B \in L$ (vacuously if $b_1 - r = r_Q$), giving $\widetilde{Q}(B) = \bigl(\begin{smallmatrix} P_Q(B) & Q_Q(B) \\ R_{Q, 1}(B) & 0 \\ R_{Q, 2}(B) & 0 \end{smallmatrix}\bigr)$.

For any $B \in L$, we have $B_0 + B \in L$, $\widetilde{R}(B_0) \widetilde{Q}(B_0) = 0$, and $\widetilde{R}(B) \widetilde{Q}(B) = 0$, so polarization at $B_0 + B$ gives
\[
  0 = \widetilde{R}(B_0 + B)\,\widetilde{Q}(B_0 + B) = \widetilde{R}(B_0)\,\widetilde{Q}(B) + \widetilde{R}(B)\,\widetilde{Q}(B_0).
\]
Writing $\widetilde{R}(B) = \bigl(\begin{smallmatrix} R_{\mathrm{top}, 1}(B) & R_{11}(B) & R_{12}(B) \\ R_{\mathrm{top}, 2}(B) & R_{21}(B) & R_{22}(B) \end{smallmatrix}\bigr)$ and restricting the polarization identity to the first $r_Q$ columns yields
\[
  \begin{pmatrix} 0 & I_{r_R} & 0 \\ 0 & 0 & 0 \end{pmatrix} \begin{pmatrix} P_Q(B) \\ R_{Q, 1}(B) \\ R_{Q, 2}(B) \end{pmatrix}
  + \begin{pmatrix} R_{\mathrm{top}, 1}(B) & R_{11}(B) & R_{12}(B) \\ R_{\mathrm{top}, 2}(B) & R_{21}(B) & R_{22}(B) \end{pmatrix} \begin{pmatrix} I_{r_Q} \\ 0 \\ 0 \end{pmatrix}
  = \begin{pmatrix} R_{Q, 1}(B) + R_{\mathrm{top}, 1}(B) \\ R_{\mathrm{top}, 2}(B) \end{pmatrix} = 0,
\]
so $R_{\mathrm{top}, 1}(B) = -R_{Q, 1}(B)$ and $R_{\mathrm{top}, 2}(B) = 0$ for every $B \in L$.

Finally, we swap the first two block columns of $\widetilde{R}$; this puts $\widetilde{R}(B_0) = \diag(I_{r_R}, 0)$ and $\widetilde{R}(B) = \bigl(\begin{smallmatrix} R_{11}(B) & (-R_{Q, 1}(B) \mid R_{12}(B)) \\ R_{21}(B) & (0 \mid R_{22}(B)) \end{smallmatrix}\bigr)$. Because $\crk(\widetilde{R}) = r_R < r$,~\cite[Lemma~3.1(1)]{Tom26c} forces the bottom-right block $(0 \mid R_{22}(B))$ to vanish identically (vacuously if $c_1 - r = r_R$), so $R_{22}(B) = 0$.

(3) Extracting the $t^{-1}$-coefficients of the vanishing Schur complements of $t I_{r_Q} + P_Q(B)$ in $\widetilde{Q}(t B_0 + B)$ and $t I_{r_R} + R_{11}(B)$ in $\widetilde{R}(t B_0 + B)$ gives all four identities (vacuously when $Q_Q$ or $R_{21}$ is empty).
\end{proof}

\section{Proof of Theorem~\ref{thm:cube-root}}\label{sec:cuberoot}

We now prove Theorem~\ref{thm:cube-root}.

\begin{proof}[Proof of Theorem~\ref{thm:cube-root}]
Put $y := 2^\alpha = x^{-1} > 1$, so $(1 - x)/x = y - 1$ and $(2 - x - x^2)/x^2 = 2 y^2 - y - 1 = (2y + 1)(y - 1)$. Let $y_0 := \frac{1 + \sqrt{17}}{4} \approx 1.2808$ ($\alpha_0 := \log_2 y_0 \approx 0.3570$) be the unique root of $(2y + 1)(y - 1) = 1$ in $(1, \infty)$. On $(1, y_0]$, both $g_1(y) := y - 1$ and $g_2(y) := (2y + 1)(y - 1)$ are strictly increasing and take values in $(0, 1]$, so $\log g_j(y) \le 0$ and
\[
  \frac{d}{dy}\left(\frac{\log g_j(y)}{\log y}\right) = \frac{\frac{g_j'(y)}{g_j(y)}\log y - \frac{\log g_j(y)}{y}}{(\log y)^2} > 0 \qquad (j = 1, 2).
\]
Hence $f_1(\alpha) = g_1(2^\alpha)^{1/\alpha} + g_2(2^\alpha)^{1/\alpha}$ is strictly increasing on $(0, \alpha_0]$ from $\lim_{\alpha \to 0^+} f_1(\alpha) = 0$ to $f_1(\alpha_0) = (y_0 - 1)^{1/\alpha_0} + 1 > 1$, while for $\alpha > \alpha_0$ we already have $g_2(2^\alpha) > 1$ and therefore $f_1(\alpha) > 1$. Thus $f_1(\alpha) = 1$ has a unique positive root $\alpha_1^* \in (0, \alpha_0)$ ($\alpha_1^* \approx 0.354366 > \frac{1}{3}$), and $f_1(\alpha) < 1$ for every $0 < \alpha < \alpha_1^*$.

Fix $0 < \alpha < \alpha_1^*$. For any $c \in (0, 1]$ and integer $r \ge 1$, define
\begin{align*}
  u(r) &:= c\, r^{\alpha - 1}, &
  \gamma(r) &:= 1 - \left(\frac{1 - u(r)}{2}\right)^{\!\alpha}, \\
  \beta_Q(r) &:= \frac{1 - 2 u(r)}{4}, &
  \beta_R(r) &:= \frac{1 - 3 u(r)}{4}, \\
  A(r) &:= 1 - \beta_Q(r)^\alpha, &
  B(r) &:= 1 - \beta_R(r)^\alpha.
\end{align*}
Notice that $A(r) - \gamma(r) = (\frac{1 - u(r)}{2})^\alpha - (\frac{1 - 2 u(r)}{4})^\alpha > 0$ whenever $0 < u(r) < \frac{1}{2}$, and $B(r) \ge A(r)$. As $u \to 0^+$, $\gamma \to 1 - x$, $\beta_Q, \beta_R \to \frac{1}{4}$, $A, B \to 1 - x^2$, and
\[
  (A - \gamma)^{1/\alpha} + (B + \gamma)^{1/\alpha} \longrightarrow \bigl(x(1 - x)\bigr)^{1/\alpha} + \bigl(2 - x - x^2\bigr)^{1/\alpha} = \frac{1}{4}\, f_1(\alpha) < \frac{1}{4} = \lim_{u \to 0^+} \beta_R.
\]
Therefore, with $c = 1$, there exists an integer $R_0 \ge 16$ such that at $r_0 := R_0 + 1$ we have $u_0 := u(r_0) < \frac{1}{6}$ and
\begin{equation}\label{eq:T1}
  F_{r_0}\bigl(\gamma(r_0)\bigr) := \bigl(A(r_0) - \gamma(r_0)\bigr)^{1/\alpha} + \bigl(B(r_0) + \gamma(r_0)\bigr)^{1/\alpha} \le \beta_R(r_0).
\end{equation}
For any $s \in [0, \gamma(r_0)]$, the function $F_{r_0}(s) := (A(r_0) - s)^{1/\alpha} + (B(r_0) + s)^{1/\alpha}$ has second derivative $F_{r_0}''(s) > 0$ (since $1/\alpha > 1$) and $F_{r_0}'(0) = \frac{1}{\alpha}(B(r_0)^{1/\alpha - 1} - A(r_0)^{1/\alpha - 1}) \ge 0$ (since $B(r_0) \ge A(r_0)$), so $F_{r_0}$ is strictly increasing on $[0, \gamma(r_0)]$. Now set $c(\alpha) := R_0^{-\alpha} \in (0, 1]$, which satisfies $c(\alpha)\, t^\alpha \le 1 \le \Delta(t)$ for every $1 \le t \le R_0$. Lowering $c$ from $1$ to $c(\alpha)$ decreases $u(r_0)$ (or leaves it unchanged), thereby decreasing $\gamma(r_0)$, $A(r_0)$, and $B(r_0)$ and increasing $\beta_R(r_0)$; hence~\eqref{eq:T1} continues to hold at $c = c(\alpha)$ by the strict increase of $F_{r_0}$ at $c = 1$:
\[
  \bigl(A_c - \gamma_c\bigr)^{1/\alpha} + \bigl(B_c + \gamma_c\bigr)^{1/\alpha}
  \le \bigl(A_1 - \gamma_c\bigr)^{1/\alpha} + \bigl(B_1 + \gamma_c\bigr)^{1/\alpha}
  \le F_{r_0, 1}(\gamma_1) \le \beta_{R, 1} \le \beta_{R, c},
\]
where subscripts $1$ and $c$ indicate evaluation at $c = 1$ and $c = c(\alpha)$.

For the explicit cube-root bound of part~(2), take $\alpha = \frac{1}{3}$, $c = \frac{3}{4}$, and $R_0 = 128$. By~\cite[Theorem~1.2(1)--(2)]{Tom26c}, we have $\Delta(1) = \Delta(2) = 1$, $\Delta(3) = \Delta(4) = \Delta(6) = 2$, $\Delta(5) = 3$, $\Delta(t) \ge 3$ for $7 \le t \le 63$, and $\Delta(t) \ge \lfloor (\log_2 t)/3 \rfloor + 2 = 4$ for $64 \le t \le 128$. Since $\frac{3}{4}\cdot 2^{1/3} < 0.945 < 1$, $\frac{3}{4}\cdot 6^{1/3} < 1.363 < 2$, $\frac{3}{4}\cdot 63^{1/3} < 2.985 < 3$, and $\frac{3}{4}\cdot 128^{1/3} < 3.780 < 4$, the base inequality $c t^{1/3} \le \Delta(t)$ holds for all $1 \le t \le 128$. At $r_0 = 129$, $u_0 < 0.0294 < \frac{1}{6}$ and $F_{129}(\gamma(129)) < 0.2244 < 0.2279 < \beta_R(129)$, confirming~\eqref{eq:T1}.

Set $g(0) := 0$ and $g(t) := c\, t^\alpha$ for $t \ge 1$. We prove $M(r) \le 2r - g(r)$ for all $r \ge 0$ by strong induction on $r$. For $0 \le r \le R_0$, the bound holds by the choice of $c$ and $R_0$. Let $r > R_0$ (so $u := u(r) \le u_0 < \frac{1}{6}$) and assume $M(m) \le 2m - g(m)$ for all $0 \le m < r$. Suppose for contradiction that $L \subseteq \Mat_{c_1 \times b_1}(\overline{F})$ has $\crk(L) = r$ and $N := \ncrk(L) - r > r - g(r) = (1 - u) r > 0$. Since $b_1, c_1 \ge \ncrk(L) > r$, decompose $L$ around a rank-$r$ element $A = \diag(I_r, 0)$ into $\bigl(\begin{smallmatrix} P & Q \\ R & 0 \end{smallmatrix}\bigr)$, with $r_Q := \crk(Q)$, $r_R := \crk(R)$, $r_Q + r_R \le r$, and $\ncrk(Q), \ncrk(R) \ge N > r - g(r) > 0$~\cite[Lemma~3.1(2)]{Tom26c}. In particular $1 \le r_Q, r_R < r$. Transposing $L$ if necessary, assume $r_Q \le r_R$ (hence $r_Q \le r / 2$).

\emph{Step 1: Bounding $r_Q$, $r_R$, and the imbalance $t$.}
Put $t := \max(0, 2 r_R - r) / (c r^\alpha) \ge 0$. If $2 r_R \le r$, then $t = 0$ and $2 r_Q \le 2 r_R \le r$. If $2 r_R > r$, then $2 r_R = r + t\, c r^\alpha$, and $r_Q \le r - r_R$ gives $2 r_Q \le r - t\, c r^\alpha$; moreover, the induction hypothesis on $r_Q < r$ gives $2 r_Q - g(r_Q) \ge M(r_Q) \ge N > r - c r^\alpha$, so $r_Q > \frac{1 - u}{2} r$ and hence
\[
  t\, c r^\alpha \le r - 2 r_Q < c r^\alpha - g(r_Q) < \gamma(r)\, c r^\alpha,
\]
yielding $t < \gamma(r)$. Thus in both cases,
\begin{equation}\label{eq:t-bounds}
  0 \le t < \gamma(r), \qquad 2 r_Q \le r - t\, c r^\alpha, \qquad 2 r_R \le r + t\, c r^\alpha.
\end{equation}
Since $t < \gamma(r) < 1$ and $u < \frac{1}{6}$, we have $r_R < \frac{1 + u}{2} r < (1 - u) r < N$ and $r_Q \le \frac{r}{2} < N$.

\emph{Step 2: Bounding the inner slack parameters $\Delta_{R'}$ and $\Delta_{Q_R}$.}
Apply Lemma~\ref{lem:twosided-form} to $L$ to obtain the simultaneous canonical forms $\widetilde{Q}$ and $\widetilde{R}$ with shared $r_R \times r_Q$ block $R_{Q, 1}$ and $\epsilon := r - r_Q - r_R \ge 0$.

Inside $\widetilde{Q}^T$, the matrix space has size $(b_1 - r) \times r$, commutative rank $r_Q \ge 1$ with $b_1 - r \ge \ncrk(Q) \ge N > r_Q$ and $r > r_Q$, and $N_Q := \ncrk(Q) - r_Q \ge N - r_Q > 0$. Set $r_{\min, Q} := \min\{m \ge 0 : M(m) \ge N_Q\}$. For each $m \in \{\crk(Q_Q), r_{\min, Q}\}$, we have $m \le r_Q < r$ and
\[
  2m - g(m) \ge M(m) \ge N_Q > (r - g(r)) - r_Q \ge \frac{r}{2} - g(r) = 2\beta_Q(r)\, r.
\]
Hence $m > \beta_Q(r)\, r$, and substituting $g(m) > c\,\beta_Q(r)^\alpha r^\alpha$ back gives $2m > r - r_Q - A(r)\, c r^\alpha$. We sum these two inequalities over $m \in \{\crk(Q_Q), r_{\min, Q}\}$, divide by $2$ and subtract the result from $r_Q$; this gives
\begin{equation}\label{eq:DeltaRp}
  \Delta_{R'} := \bigl(r_Q - \crk(Q_Q)\bigr) - r_{\min, Q} < (2 r_Q - r) + A(r)\, c r^\alpha \le \bigl(A(r) - t\bigr)\, c r^\alpha.
\end{equation}

Similarly, swap the first two block columns of $\widetilde{R}$ so that $\widetilde{R}(B_0) = \diag(I_{r_R}, 0)$ and $\widetilde{R}(B) = \bigl(\begin{smallmatrix} R_{11}(B) & Q_R(B) \\ R_{21}(B) & 0 \end{smallmatrix}\bigr)$ with $Q_R := (-R_{Q, 1} \mid R_{12})$. This space has size $(c_1 - r) \times r$, commutative rank $r_R \ge 1$ with $c_1 - r \ge \ncrk(R) \ge N > r_R$ and $r > r_R$, and $N_R := \ncrk(R) - r_R \ge N - r_R > 0$. Set $r_{\min, R} := \min\{m \ge 0 : M(m) \ge N_R\}$. For each $m \in \{\crk(R_{21}), r_{\min, R}\}$, we have $m \le r_R < r$ and
\[
  2m - g(m) \ge M(m) \ge N_R > (r - g(r)) - r_R \ge r - g(r) - \frac{r + g(r)}{2} = 2\beta_R(r)\, r.
\]
Hence $m > \beta_R(r)\, r$, and substituting $g(m) > c\,\beta_R(r)^\alpha r^\alpha$ back gives $2m > r - r_R - B(r)\, c r^\alpha$. The same computation, now with $m \in \{\crk(R_{21}), r_{\min, R}\}$ and subtracting from $r_R$, gives
\begin{equation}\label{eq:DeltaQR}
  \Delta_{Q_R} := \bigl(r_R - \crk(R_{21})\bigr) - r_{\min, R} < (2 r_R - r) + B(r)\, c r^\alpha \le \bigl(B(r) + t\bigr)\, c r^\alpha.
\end{equation}

\emph{Step 3: Two-sided compression bounds on $R_{Q, 1}$ and contradiction.}
Let $(p_1, q_1)$ be any minimal compression of $R_{Q, 1} \subseteq \Mat_{r_R \times r_Q}(\overline{F})$ ($p_1 + q_1 = \ncrk(R_{Q, 1})$), written in adapted bases of $\overline{F}^{r_R}$ and $\overline{F}^{r_Q}$ as
\[
  R_{Q, 1} = \begin{pmatrix} R_{1, u} & R_{1, c} \\ 0 & R_{2, c} \end{pmatrix}
\]
($p_1$ and $r_R - p_1$ rows; $r_Q - q_1$ and $q_1$ columns), and put $u_1 := \crk(R_{1, u}) \le r_R < r$ and $v_1 := \crk(R_{2, c}) \le r_Q < r$. By minimality of $(p_1, q_1)$, we have $\ncrk(R_{1, u}) = p_1 \le M(u_1) \le 2 u_1 - g(u_1)$ and $\ncrk(R_{2, c}) = q_1 \le M(v_1) \le 2 v_1 - g(v_1)$.

If we cover $\widetilde{Q}$ by its first $r_Q$ rows, the $\epsilon$ rows of $R_{Q, 2}$ and the $(p_1, q_1)$-compression of $R_{Q, 1}$, we get $N \le \ncrk(Q) \le r_Q + \epsilon + p_1 + q_1 = (r - r_R) + p_1 + q_1$, so $p_1 + q_1 \ge N - r + r_R > r_R - g(r)$. Since $2 r_R > r - g(r)$ (from $2 r_R - g(r_R) \ge N > r - g(r)$), it follows that
\begin{equation}\label{eq:u1v1-lb}
  2(u_1 + v_1) \ge p_1 + q_1 > r_R - g(r) > \frac{1 - 3 u}{2}\, r = 2\beta_R(r)\, r,
  \quad \text{so} \quad
  \frac{u_1 + v_1}{r} > \beta_R(r).
\end{equation}

Inside $\widetilde{Q}^T = \bigl(\begin{smallmatrix} P_Q^T & R_Q^T \\ Q_Q^T & 0 \end{smallmatrix}\bigr)$, where $R_Q^T = (R_{Q, 1}^T \mid R_{Q, 2}^T)$, the $(p_1, q_1)$-compression of $R_{Q, 1}$ together with all $\epsilon$ columns of $R_{Q, 2}^T$ gives a $(q_1, p_1 + \epsilon)$-compression of $R_Q^T$ whose top-right block is $R_{2, c}^T$ of rank $v_1$. Applying~\cite[Lemma~3.1(1)]{Tom26f} to $\widetilde{Q}^T$ gives $q_1 \ge 2 v_1 - \Delta_{R'}$, and combining with~\eqref{eq:DeltaRp} yields
\begin{equation}\label{eq:gv1-ub}
  g(v_1) \le 2 v_1 - q_1 \le \Delta_{R'} < \bigl(A(r) - t\bigr)\, c r^\alpha.
\end{equation}
Symmetrically, inside $\widetilde{R} = \bigl(\begin{smallmatrix} R_{11} & Q_R \\ R_{21} & 0 \end{smallmatrix}\bigr)$ with $Q_R = (-R_{Q, 1} \mid R_{12})$, the $(p_1, q_1)$-compression of $-R_{Q, 1}$ together with all $\epsilon$ columns of $R_{12}$ gives a $(p_1, q_1 + \epsilon)$-compression of $Q_R$ whose top-right block is $-R_{1, u}$ of rank $u_1$. Applying~\cite[Lemma~3.1(1)]{Tom26f} to $\widetilde{R}$ gives $p_1 \ge 2 u_1 - \Delta_{Q_R}$, and combining with~\eqref{eq:DeltaQR} yields
\begin{equation}\label{eq:gu1-ub}
  g(u_1) \le 2 u_1 - p_1 \le \Delta_{Q_R} < \bigl(B(r) + t\bigr)\, c r^\alpha.
\end{equation}

Because $g(v_1) \ge 0$,~\eqref{eq:gv1-ub} ensures $A(r) - t > 0$, while $B(r) + t > 0$. We divide~\eqref{eq:gv1-ub} and~\eqref{eq:gu1-ub} by $c r^\alpha$ and raise both sides to the power $1/\alpha$ (this remains valid if $v_1 = 0$ or $u_1 = 0$). Adding the two results and using~\eqref{eq:u1v1-lb}, we obtain
\[
  \beta_R(r) < \frac{u_1 + v_1}{r} < \bigl(A(r) - t\bigr)^{1/\alpha} + \bigl(B(r) + t\bigr)^{1/\alpha}.
\]
Because $r \ge r_0$ implies $u(r) \le u(r_0)$, we have $A(r) \le A(r_0)$, $B(r) \le B(r_0)$, $t < \gamma(r) \le \gamma(r_0)$, and $\beta_R(r) \ge \beta_R(r_0)$. Using the strict increase of $F_{r_0}$ on $[0, \gamma(r_0)]$ and~\eqref{eq:T1}, we conclude
\[
  \beta_R(r_0) \le \beta_R(r) < \bigl(A(r) - t\bigr)^{1/\alpha} + \bigl(B(r) + t\bigr)^{1/\alpha} \le F_{r_0}(t) \le F_{r_0}\bigl(\gamma(r_0)\bigr) \le \beta_R(r_0),
\]
a contradiction. Thus $M(r) \le 2r - c\, r^\alpha$ for every $r \ge 1$, and the slice-rank bound follows from~\cite[Theorem~1.2(4) and Lemma~2.1]{Tom26c}.
\end{proof}

\section{Coupling with Schur-Complement Compression}\label{sec:coupled}

We now prove Theorem~\ref{thm:coupled-3948} by combining Lemma~\ref{lem:twosided-form} with the Schur-complement compression bound of~\cite[Proposition~2.2]{Tom26g}.

\begin{proof}[Proof of Theorem~\ref{thm:coupled-3948}]
First we verify the uniqueness of $\alpha_{2A}^*$, $\alpha_{\mathrm{vlo0}}$, and $\alpha_2^*$, together with the limiting auxiliary inequalities. Set $y := 2^\alpha = x^{-1} > 1$, so that
\begin{align*}
  t_{\mathrm{eff}}(\alpha) &= \frac{(5y - 6)(y + 1)}{5 y^2}, \\
  a(y) &:= 1 - x^2 - t_{\mathrm{eff}}(\alpha) = \frac{y + 1}{5 y^2} > 0, \qquad
  b(y) := 1 - x^2 + t_{\mathrm{eff}}(\alpha) = \frac{(10y - 11)(y + 1)}{5 y^2}.
\end{align*}
On $y \in (1, 4)$ (i.e., $0 < \alpha < 2$), we have $\frac{y + 1}{5} \in (\frac{2}{5}, 1)$, so $\log((y + 1)/5) < 0$ and the quotient $\frac{\log a(y)}{\log y} = -2 + \frac{\log((y + 1)/5)}{\log y}$ has strictly positive $y$-derivative. Meanwhile, $b(y) = 2 - \frac{1}{5y} - \frac{11}{5 y^2}$ strictly increases on $(1, \infty)$, vanishes at $y = \frac{11}{10}$ ($\alpha = \log_2(11/10) \approx 0.1375$), and equals $1$ at $y_b := \frac{1 + \sqrt{221}}{10} \approx 1.5866$ ($\alpha_b := \log_2 y_b \approx 0.6659 > \frac{1}{2}$). By the same quotient rule on $(\frac{11}{10}, y_b]$, $\frac{\log b(y)}{\log y}$ strictly increases there. Consequently both $a(2^\alpha)^{1/\alpha}$ and $b(2^\alpha)^{1/\alpha}$ are strictly increasing on $(\log_2(11/10), \frac{1}{2}]$. Since $f_{2A}(\log_2(6/5)) \approx 0.0221 < \frac{1}{4}$ and $f_{2A}(\frac{1}{2}) \approx 0.6337 > \frac{1}{4}$, the equation $f_{2A}(\alpha) = \frac{1}{4}$ has a unique root $\alpha_{2A}^* \in (\log_2(6/5), \frac{1}{2})$ ($\alpha_{2A}^* \approx 0.384359 > \frac{3}{8}$), and $f_{2A}(\alpha) < \frac{1}{4}$ on $(\log_2(6/5), \alpha_{2A}^*)$.

Because $b(2^\alpha)^{1/\alpha}$ strictly increases on $(\log_2(11/10), \frac{1}{2}]$ from $0$ to $b(\sqrt{2})^2 = \frac{83 - 18\sqrt{2}}{100} \approx 0.5754 > \frac{1}{4}$, the equation $b(2^\alpha)^{1/\alpha} = \frac{1}{4}$ has a unique root $\alpha_{\mathrm{vlo0}} \in (\log_2(11/10), \frac{1}{2})$ ($\alpha_{\mathrm{vlo0}} \approx 0.396049$). On $(\frac{1}{3}, \alpha_{\mathrm{vlo0}}]$, define
\begin{align*}
  v_{\mathrm{lo}}(\alpha) &:= \frac{1}{4} - b(2^\alpha)^{1/\alpha} \in \Bigl[0, \frac{1}{4}\Bigr), \qquad
  L(\alpha) := v_{\mathrm{lo}}(\alpha)^\alpha, \\
  R(\alpha) &:= 3(1 - x)(1 - x^2) + (1 - 3x)\, t_{\mathrm{eff}}(\alpha) = \frac{20 - 31x - 18 x^2 + 33 x^3}{5}.
\end{align*}
Because $v_{\mathrm{lo}}(\alpha) \in (0, \frac{1}{4})$ strictly decreases with $\alpha$, $L(\alpha)$ is strictly decreasing on $(\frac{1}{3}, \alpha_{\mathrm{vlo0}}]$. Next, $\frac{d}{dx}(5 R) = -31 - 36x + 99 x^2$ has a unique positive root $x_{\min} = \frac{36 + \sqrt{13572}}{198} \approx 0.770197$, corresponding to $\alpha_{R\min} := -\log_2 x_{\min} \approx 0.376701 < \alpha_{2A}^*$. On $[\frac{1}{3}, \alpha_{R\min}]$, $R(\alpha)$ decreases ($\frac{dR}{dx} > 0$), so $L(\alpha) \ge L(\alpha_{R\min}) \approx 0.3338 > 0.1112 \approx R(\frac{1}{3}) \ge R(\alpha)$, ruling out any root there. On $[\alpha_{R\min}, \alpha_{\mathrm{vlo0}}]$, $L(\alpha)$ strictly decreases while $R(\alpha)$ strictly increases ($\frac{dR}{dx} < 0$), with $L(\alpha_{R\min}) > R(\alpha_{R\min})$ and $L(\alpha_{\mathrm{vlo0}}) = 0 < 0.1059 \approx R(\alpha_{\mathrm{vlo0}})$. Thus $L(\alpha) = R(\alpha)$ has a unique root $\alpha_2^* \in (\frac{1}{3}, \alpha_{\mathrm{vlo0}})$ ($\alpha_2^* \approx 0.394886 > \frac{39}{100}$), and $L(\alpha) > R(\alpha)$ holds throughout $(\frac{1}{3}, \alpha_2^*)$.

For the limiting auxiliary inequalities, note that $\eta_\infty(\alpha) := (1 - y^{-1})^{1/\alpha}$ and $v_{\mathrm{hi}}(\alpha) := (1 - y^{-2})^{1/\alpha}$ are strictly increasing on $(0, \frac{1}{2})$ by the same quotient rule on $1 - y^{-1}, 1 - y^{-2} \in (0, 1)$. Setting $w_{\min}(\alpha) := \frac{1}{4} - v_{\mathrm{hi}}(\alpha)$, it follows that $\frac{1}{4} - \frac{3}{2}\eta_\infty(\alpha)$, $2(\frac{1}{4} - \frac{1}{2}\eta_\infty(\alpha))^\alpha - 1$, $w_{\min}(\alpha)$, $2(w_{\min}(\alpha)/2)^\alpha - b(2^\alpha)$, and $6 x\, w_{\min}(\alpha)^\alpha - \frac{30 - 2x - 32 x^2}{5}$ are all strictly decreasing on $(0, \frac{2}{5}]$. Direct evaluation at $\alpha = \frac{2}{5} > \alpha_2^* > \alpha_{2A}^*$ gives values exceeding $0.206$, $0.121$, $0.131$, $0.089$, and $0.00059$, respectively, so all five quantities remain strictly positive throughout $(0, \alpha_2^*]$. Moreover, on $(\log_2(6/5), \frac{2}{5}]$ we have $0 < t_{\mathrm{eff}}(\alpha) < \min(1 - x^2, 1 - x)$ (since $a(y) > 0$ and $(1 - x) - t_{\mathrm{eff}}(\alpha) = \frac{2x(3x - 2)}{5} > 0$ for $\alpha < \log_2(3/2) \approx 0.5850$). Finally, on $[\alpha_{2A}^*, \alpha_2^*)$ we have $v_{\mathrm{lo}}(\alpha) < v_{\mathrm{hi}}(\alpha)$, because $b(2^\alpha)^{1/\alpha} + (1 - x^2)^{1/\alpha} > f_{2A}(\alpha) \ge \frac{1}{4}$ (as $1 - x^2 > a(2^\alpha)$ whenever $t_{\mathrm{eff}}(\alpha) > 0$).

\medskip
\noindent (1) If $0 < \alpha \le \log_2(6/5)$, the bound follows immediately from any $\alpha' \in (\log_2(6/5), \alpha_{2A}^*)$ since $r^\alpha \le r^{\alpha'}$ for every $r \ge 1$. Fix $\alpha \in (\log_2(6/5), \alpha_{2A}^*)$. Keep the notation $u(r), \gamma(r), \beta_Q(r), \beta_R(r), A(r), B(r)$ of Section~\ref{sec:cuberoot}, and set
\[
  \beta_0(r) := \beta_R(r), \qquad
  \eta_1(r) := \gamma(r)^{1/\alpha}, \qquad
  h_0(r) := 5\,\beta_0(r)^\alpha + \bigl(\beta_0(r) - u(r)\bigr)^\alpha,
\]
\[
  t_{\mathrm{cap}}(r) := \frac{4 + \gamma(r) - h_0(r)}{5}, \qquad
  t_{\mathrm{eff}}(r) := \min\bigl(\gamma(r),\; t_{\mathrm{cap}}(r)\bigr).
\]
As $u \in (0, \frac{1}{8})$ decreases, $\gamma(r)$ decreases while $\beta_0(r)$, $\beta_0(r) - u(r)$, and $h_0(r)$ increase, so both $\gamma(r)$ and $t_{\mathrm{cap}}(r)$ strictly decrease. By the limiting inequalities established above ($f_{2A}(\alpha) < \frac{1}{4}$ and $0 < t_{\mathrm{eff}}(\alpha) < 1 - x^2$), with $c = 1$ there exists $R_0 \ge 16$ such that at $r_0 := R_0 + 1$ the four auxiliary conditions
\begin{equation}\label{eq:AUX}
  u_0 < \frac{1}{8}, \quad
  \beta_0(r_0) - u_0 - \frac{3}{2}\,\eta_1(r_0) > 0, \quad
  2\Bigl(\beta_0(r_0) - \frac{1}{2}\,\eta_1(r_0)\Bigr)^{\!\alpha} > 1, \quad
  0 < t_{\mathrm{eff}}(r_0) < A(r_0)
\end{equation}
and the threshold inequality
\begin{equation}\label{eq:T2A}
  F_{r_0}\bigl(t_{\mathrm{eff}}(r_0)\bigr) := \bigl(A(r_0) - t_{\mathrm{eff}}(r_0)\bigr)^{1/\alpha} + \bigl(B(r_0) + t_{\mathrm{eff}}(r_0)\bigr)^{1/\alpha} \le \beta_R(r_0)
\end{equation}
all hold. Put $c(\alpha) := R_0^{-\alpha} \in (0, 1]$, so $c(\alpha)\, t^\alpha \le 1 \le \Delta(t)$ for all $1 \le t \le R_0$. Lowering $c$ from $1$ to $c(\alpha)$ decreases $u_0, \gamma, \eta_1, A, B, t_{\mathrm{cap}}, t_{\mathrm{eff}}$ and increases $\beta_0, \beta_R$. Because $t_{\mathrm{eff}}(r_0) \le \gamma(r_0) < A(r_0)$ holds automatically for $0 < u < \frac{1}{2}$ and $\lim_{u \to 0^+} t_{\mathrm{cap}} = t_{\mathrm{eff}}(\alpha) > 0$, both~\eqref{eq:AUX} and~\eqref{eq:T2A} are preserved at $c = c(\alpha)$ (using the strict increase of $F_{r_0, 1}$ on $[0, t_{\mathrm{eff}, 1}]$ just as in Section~\ref{sec:cuberoot}).

We claim that~\eqref{eq:AUX} alone (without using~\eqref{eq:T2A}) forces any minimal counterexample $L$ at rank $r > R_0$ (with $r_Q \le r_R$) to satisfy
\begin{equation}\label{eq:t-lt-tcap}
  t < t_{\mathrm{cap}}(r).
\end{equation}
Indeed, put $r_{\min} := \min\{m \ge 0 : M(m) \ge N\}$ and $\phi := \max(0, \frac{r}{2} - r_R)$. By the induction hypothesis on $r_R$ and $r_{\min}$, both exceed $\frac{r}{2} - \frac{\gamma(r)}{2} c r^\alpha$, so $\phi < \frac{\gamma(r)}{2} c r^\alpha$. If $2 r_R \le r$, then $t = 0$, $2 r_Q \le r - 2\phi$, and $\Delta_Q := (r - r_R) - r_{\min} < \frac{\gamma(r)}{2} c r^\alpha + \phi$. If $2 r_R > r$, then $\phi = 0$, $r - r_R = \frac{r}{2} - \frac{t}{2} c r^\alpha$, $2 r_Q \le r - t\, c r^\alpha$, and $\Delta_Q = (r - r_R) - r_{\min} < \frac{\gamma(r) - t}{2} c r^\alpha$. In both cases ($t \cdot \phi = 0$), passing to a maximal-$p^*$ minimal compression $(p^*, q^*)$ of $Q$ exactly as in~\cite[Section~3, Step~2]{Tom26g} gives $g_{q^*} := 2k - q^* < (1 - t)\, c r^\alpha - 2\phi - \delta_1$ and $\Delta' := \Delta_Q - \delta_1 < \frac{\gamma(r) - t}{2} c r^\alpha + \phi - \delta_1$ with $\theta := c_{12} / r \in [0, \eta_1(r))$. Applying~\cite[Proposition~2.2]{Tom26g} to $Q_{21}$ exactly as in~\cite[Section~3, Step~3]{Tom26g} (whose hypotheses use only the first three inequalities of~\eqref{eq:AUX}) yields
\begin{align*}
  0 < k + p_c + M(\mathrm{arg}) - q^*
  &\le 4 g_{q^*} - 3 g(r_{Q_Q}) - 2 g(k - r_{Q_Q}) + 2\Delta' - g(c_{12}') - g(\mathrm{arg}) \\
  &< \bigl(4 + \gamma(r) - 5t - h(\theta)\bigr)\, c r^\alpha - 6\phi,
\end{align*}
where $h(\theta) := 5(\beta_0(r) - \frac{1}{2}\theta)^\alpha + (\beta_0(r) - u(r) - \frac{1}{2}\theta)^\alpha + 6\theta^\alpha$ satisfies $h'(\theta) > 0$ on $(0, \eta_1(r)]$ by~\eqref{eq:AUX}. Hence $h(\theta) \ge h(0) = h_0(r)$, forcing $4 + \gamma(r) - 5t - h_0(r) > 0$, i.e.,~\eqref{eq:t-lt-tcap}.

Combining~\eqref{eq:t-bounds} and~\eqref{eq:t-lt-tcap} gives $0 \le t < t_{\mathrm{eff}}(r) \le t_{\mathrm{eff}}(r_0) < A(r_0)$. Step~3 of Theorem~\ref{thm:cube-root} together with the strict increase of $F_{r_0}$ on $[0, t_{\mathrm{eff}}(r_0)]$ and~\eqref{eq:T2A} then yields
\[
  \beta_R(r_0) \le \beta_R(r) < \bigl(A(r) - t\bigr)^{1/\alpha} + \bigl(B(r) + t\bigr)^{1/\alpha} \le F_{r_0}(t) \le F_{r_0}\bigl(t_{\mathrm{eff}}(r_0)\bigr) \le \beta_R(r_0),
\]
a contradiction. For the explicit bound at $\alpha = \frac{3}{8}$, $c = \frac{2}{3}$, $R_0 = 1024$:~\cite[Theorem~1.2(1)]{Tom26c} covers $1 \le t \le 15$ (since $\frac{2}{3}\cdot 2^{3/8} < 0.865 < 1$, $\frac{2}{3}\cdot 6^{3/8} < 1.306 < 2$, and $\frac{2}{3}\cdot 15^{3/8} < 1.842 < 3$), while~\cite[Theorem~1.2(1)]{Tom26g} gives $\Delta(t) \ge \lfloor \log_2 t \rfloor$ for $16 \le t \le 1024$ (and checking the right endpoint of each dyadic block up to $\frac{2}{3}\cdot 1023^{3/8} < 8.967 < 9$ confirms $\frac{2}{3} t^{3/8} \le \Delta(t)$ throughout $1 \le t \le 1024$). At $r_0 = 1025$, $u_0 < 0.00876$,~\eqref{eq:AUX} holds with $t_{\mathrm{eff}}(1025) = t_{\mathrm{cap}}(1025) < 0.14146$, and $F_{1025}(t_{\mathrm{eff}}(1025)) < 0.23561 < 0.24343 < \beta_R(1025)$.

\medskip
\noindent (2) For $0 < \alpha < \alpha_{2A}^*$, the bound is already proved in part~(1). Fix $\alpha \in [\alpha_{2A}^*, \alpha_2^*)$. Retain only the four auxiliary conditions~\eqref{eq:AUX} of part~(1) (dropping~\eqref{eq:T2A}), which still guarantee $0 \le t < t_{\mathrm{eff}}(r) \le t_{\mathrm{eff}}(r_0) < A(r_0)$ for every minimal counterexample $L$ at rank $r > R_0$. Set
\[
  v_{\mathrm{lo}, 0} := \max\Bigl(0,\; \beta_R(r_0) - \bigl(B(r_0) + t_{\mathrm{eff}}(r_0)\bigr)^{1/\alpha}\Bigr), \qquad
  v_{\mathrm{hi}, 0} := A(r_0)^{1/\alpha}, \qquad
  w_{\min} := \beta_R(r_0) - v_{\mathrm{hi}, 0},
\]
\[
  \phi_{r_0}(s) := 2 s^\alpha + 5\left(\frac{\beta_R(r_0) - s - (B(r_0) + t_{\mathrm{eff}}(r_0)) u_0}{2}\right)^{\!\alpha} + \left(\frac{\beta_R(r_0) - s - 3(B(r_0) + t_{\mathrm{eff}}(r_0)) u_0}{2}\right)^{\!\alpha},
\]
and $\mathrm{RHS}(r_0) := 2 A(r_0) + 4 B(r_0) + 2 t_{\mathrm{eff}}(r_0)$. At $u_0 = 0$, observe that
\[
  \phi(v_{\mathrm{lo}}(\alpha)) - \mathrm{RHS}(\alpha) = 2 v_{\mathrm{lo}}(\alpha)^\alpha + 6 x\bigl(1 - x^2 + t_{\mathrm{eff}}(\alpha)\bigr) - \bigl(6(1 - x^2) + 2 t_{\mathrm{eff}}(\alpha)\bigr) = 2\bigl(L(\alpha) - R(\alpha)\bigr) > 0,
\]
while $\phi(v_{\mathrm{hi}}(\alpha)) - \mathrm{RHS}(\alpha) = 6 x\, w_{\min}(\alpha)^\alpha - \frac{30 - 2x - 32 x^2}{5} > 0$, $v_{\mathrm{lo}}(\alpha) < v_{\mathrm{hi}}(\alpha)$, $w_{\min}(\alpha) > 0$, and $2(w_{\min}(\alpha)/2)^\alpha > b(2^\alpha)$. Therefore, with $c = 1$, there exists $R_0 \ge 16$ such that at $r_0 := R_0 + 1$,~\eqref{eq:AUX} holds together with
\begin{equation}\label{eq:AUX2}
\begin{gathered}
  v_{\mathrm{lo}, 0} < v_{\mathrm{hi}, 0}, \qquad
  w_{\min} > 3\bigl(B(r_0) + t_{\mathrm{eff}}(r_0)\bigr) u_0, \\
  2\left(\frac{w_{\min} - (B(r_0) + t_{\mathrm{eff}}(r_0)) u_0}{2}\right)^{\!\alpha} > B(r_0) + t_{\mathrm{eff}}(r_0),
\end{gathered}
\end{equation}
and the two endpoint inequalities
\begin{equation}\label{eq:T2B}
  \phi_{r_0}(v_{\mathrm{lo}, 0}) > \mathrm{RHS}(r_0) \qquad \text{and} \qquad \phi_{r_0}(v_{\mathrm{hi}, 0}) > \mathrm{RHS}(r_0).
\end{equation}
Set $c(\alpha) := R_0^{-\alpha} \in (0, 1]$. When $c$ is lowered from $1$ to $c(\alpha)$, the quantities $u_0, A(r_0), B(r_0), t_{\mathrm{eff}}(r_0)$, and $v_{\mathrm{hi}, 0}$ decrease while $\beta_R(r_0)$, $w_{\min}$, and $v_{\mathrm{lo}, 0}$ increase; this preserves~\eqref{eq:AUX} and the last two inequalities of~\eqref{eq:AUX2}, and shrinks $[v_{\mathrm{lo}, c}, v_{\mathrm{hi}, c}] \subseteq [v_{\mathrm{lo}, 1}, v_{\mathrm{hi}, 1}]$. If $v_{\mathrm{lo}, c} \ge v_{\mathrm{hi}, c}$, then the inequalities $v > v_{\mathrm{lo}, c}$ and $v < v_{\mathrm{hi}, c}$ below already yield a contradiction; otherwise $v_{\mathrm{lo}, c} < v_{\mathrm{hi}, c}$, and because $\phi_{r_0, c}(s) \ge \phi_{r_0, 1}(s)$ pointwise, $\mathrm{RHS}_c \le \mathrm{RHS}_1$, and $\phi_{r_0, 1}$ is concave on $[v_{\mathrm{lo}, 1}, v_{\mathrm{hi}, 1}]$, both endpoints $s \in \{v_{\mathrm{lo}, c}, v_{\mathrm{hi}, c}\}$ satisfy $\phi_{r_0, c}(s) \ge \phi_{r_0, 1}(s) \ge \min(\phi_{r_0, 1}(v_{\mathrm{lo}, 1}), \phi_{r_0, 1}(v_{\mathrm{hi}, 1})) > \mathrm{RHS}_1 \ge \mathrm{RHS}_c$, preserving~\eqref{eq:T2B}.

Now let $L$ be a minimal counterexample at rank $r > R_0$ (with $r_Q \le r_R$), and choose a minimal compression $(p_1', q_1')$ of $R_{Q, 1}$ with $q_1'$ as large as possible. Write $R_{Q, 1} = \bigl(\begin{smallmatrix} R_{1, u}' & R_{1, c}' \\ 0 & R_{2, c}' \end{smallmatrix}\bigr)$, $u_1' := \crk(R_{1, u}')$, $v_1' := \crk(R_{2, c}')$, $w := u_1' / r$, and $v := v_1' / r$. By~\eqref{eq:u1v1-lb},~\eqref{eq:gv1-ub},~\eqref{eq:gu1-ub}, $u(r) \le u_0$, and $t < t_{\mathrm{eff}}(r) \le t_{\mathrm{eff}}(r_0)$,
\[
  w + v > \beta_R(r) \ge \beta_R(r_0), \qquad
  v < \bigl(A(r) - t\bigr)^{1/\alpha} \le v_{\mathrm{hi}, 0}, \qquad
  w < \bigl(B(r) + t\bigr)^{1/\alpha} \le \bigl(B(r_0) + t_{\mathrm{eff}}(r_0)\bigr)^{1/\alpha},
\]
so $v \in [v_{\mathrm{lo}, 0}, v_{\mathrm{hi}, 0}]$ (immediately impossible if $v_{\mathrm{lo}, 0} \ge v_{\mathrm{hi}, 0}$) and $w > \beta_R(r_0) - v \ge w_{\min}$.

We apply~\cite[Proposition~2.2]{Tom26g} to $Q_0 := (R_{1, u}')^T \subseteq \Mat_{(r_Q - q_1') \times p_1'}(\overline{F})$ inside $\widetilde{Q}^T$:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item \emph{Uniqueness of $(0, p_1')$ for $Q_0$.} If $Q_0 = (R_{1, u}')^T$ admitted a $(u', v')$-compression of size $u' + v' \le p_1'$ with $u' \ge 1$, transposing would give a $(v', u')$-compression of $R_{1, u}'$ with $u' \ge 1$ columns. Combining with the $q_1'$ columns of $R_{Q, 1}$ would yield a $(v', q_1' + u')$-compression of $R_{Q, 1}$ of size at most $p_1' + q_1'$ with $q_1' + u' > q_1'$, contradicting maximality of $q_1'$.
  \item \emph{Size and defect of $Q_0$.} Put $g_{p_1'} := 2 u_1' - p_1'$. By~\eqref{eq:gu1-ub}, $g_{p_1'} \le \Delta_{Q_R} < (B(r) + t)\, c r^\alpha \le (B(r_0) + t_{\mathrm{eff}}(r_0)) u_0 r$. Since $u_1' = w r \ge w_{\min} r > 3(B(r_0) + t_{\mathrm{eff}}(r_0)) u_0 r$ by~\eqref{eq:AUX2}, we have $u_1' \ge 1$ and $n_{QQ}'' := p_1' - u_1' = u_1' - g_{p_1'} > 0$, so $p_1' > u_1' \ge 1$.
  \item \emph{Admissible lift inside $\widetilde{Q}^T$.} In $\widetilde{Q}^T = \bigl(\begin{smallmatrix} P_Q^T & R_Q^T \\ Q_Q^T & 0 \end{smallmatrix}\bigr)$, reorder the column blocks of $R_Q^T$ as
  \[
    R_Q^T = \begin{pmatrix} R_{1, c}'^T & R_{Q, 2, c}^T & R_{2, c}'^T \\ R_{1, u}'^T & R_{Q, 2, u}^T & 0 \end{pmatrix},
  \]
  with row sizes $(q_1', r_Q - q_1')$ and column sizes $(p_1', \epsilon, r_R - p_1')$. Any $(u, v)$-compression of $Q_0 = (R_{1, u}')^T$ (via $G_0 \in \GL_{r_Q - q_1'}(\overline{F})$ on rows and $H_0 \in \GL_{p_1'}(\overline{F})$ on columns) lifts admissibly inside $\widetilde{Q}^T$ by conjugating $\{1, \dots, r_Q\}$ via $\diag(I_{q_1'}, G_0)$ (which leaves $\diag(I_{r_Q}, 0)$ fixed), right-multiplying $R_Q^T$ by $\diag(H_0, I_\epsilon, I_{r_R - p_1'})$, and covering all $\epsilon$ columns of $R_{Q, 2}^T$. This produces a $(q_1' + u, v + \epsilon)$-compression of $R_Q^T$: every entry outside the $q_1' + u$ covered rows and $v + \epsilon$ covered columns vanishes, and its top-right block $\bigl(\begin{smallmatrix} * & R_{2, c}'^T \\ Q_{0, 12} & 0 \end{smallmatrix}\bigr)$ has commutative rank at least $v_1' + \crk(Q_{0, 12})$. By~\cite[Lemma~3.1(1)]{Tom26f} applied to $\widetilde{Q}^T$,
  \[
    q_1' + u \ge 2\bigl(v_1' + \crk(Q_{0, 12})\bigr) - \Delta_{R'}, \quad \text{so} \quad u \ge 2\crk(Q_{0, 12}) - \Delta'',
  \]
  where $\Delta'' := \Delta_{R'} - (2 v_1' - q_1') \le \Delta_{R'} - g(v_1') < (A(r) - t - v^\alpha)\, c r^\alpha$.
  \item \emph{Schur-complement contradiction.} Let $r_{Q_Q}''$, $(a'', b'')$, $\sigma''$, $c_{12}''$, $c_{21}''$, and $\mathrm{arg}''$ be the parameters of~\cite[Proposition~2.2]{Tom26g} applied to $Q_0$. Because $2 r_{Q_Q}'' > n_{QQ}'' = u_1' - g_{p_1'}$ and $2(u_1' - r_{Q_Q}'') > n_{QQ}''$, both $r_{Q_Q}''$ and $u_1' - r_{Q_Q}''$ strictly exceed $\frac{w - (B + t) u}{2}\, r$, and
  \[
    c_{12}'' + \mathrm{arg}'' \ge u_1' - r_{Q_Q}'' - g_{p_1'} > \frac{w - 3(B + t) u}{2}\, r > 0.
  \]
  Moreover, $b'' \le a'' + b'' \le u_1' + g_{p_1'} - g(r_{Q_Q}'') - g(u_1' - r_{Q_Q}'') < u_1'$ by~\eqref{eq:AUX2}, so $u_1' - b'' \ge 1$. Applying~\cite[Proposition~2.2(2)]{Tom26g} and the four-line reduction of~\cite[Section~3, Step~3]{Tom26g} (with $g_{p_1'}$ and $\Delta''$ in place of $g_{q^*}$ and $\Delta'$) yields
  \[
    0 < u_1' + p_c'' + M(\mathrm{arg}'') - p_1' \le 4 g_{p_1'} + 2\Delta'' - 3 g(r_{Q_Q}'') - 2 g(u_1' - r_{Q_Q}'') - g(c_{12}'' + \mathrm{arg}'').
  \]
  Substituting $g_{p_1'} < (B(r) + t)\, c r^\alpha$ and $\Delta'' < (A(r) - t - v^\alpha)\, c r^\alpha$ and dividing by $c r^\alpha$ gives
  \[
    2 v^\alpha + 5\left(\frac{w - (B(r) + t) u}{2}\right)^{\!\alpha} + \left(\frac{w - 3(B(r) + t) u}{2}\right)^{\!\alpha} < 2 A(r) + 4 B(r) + 2 t.
  \]
  Because $w > \beta_R(r_0) - v$, $(B(r) + t) u \le (B(r_0) + t_{\mathrm{eff}}(r_0)) u_0$, $A(r) \le A(r_0)$, $B(r) \le B(r_0)$, and $t \le t_{\mathrm{eff}}(r_0)$, we obtain $\phi_{r_0}(v) < \mathrm{RHS}(r_0)$. Yet $\phi_{r_0}$ is strictly concave on $[v_{\mathrm{lo}, 0}, v_{\mathrm{hi}, 0}]$ as a sum of three concave functions, so $\phi_{r_0}(v) \ge \min(\phi_{r_0}(v_{\mathrm{lo}, 0}), \phi_{r_0}(v_{\mathrm{hi}, 0})) > \mathrm{RHS}(r_0)$ by~\eqref{eq:T2B}, a contradiction.
\end{enumerate}

For the explicit bound at $\alpha = \frac{39}{100}$, $c = \frac{1}{2}$, $R_0 = 4096$: part~(1) gives $\Delta(t) \ge \frac{2}{3}\, t^{3/8}$ for every $t \ge 1$, and $\frac{1}{2}\, t^{39/100} \le \frac{2}{3}\, t^{3/8}$ holds whenever $t \le (4/3)^{200/3} \approx 2.13 \times 10^8$, covering the base $1 \le t \le 4096$. At $r_0 = 4097$,~\eqref{eq:AUX} and~\eqref{eq:AUX2} hold ($w_{\min} - 3(B + t_{\mathrm{eff}}) u_0 > 0.134$ and $2((w_{\min} - (B + t_{\mathrm{eff}}) u_0)/2)^{39/100} - (B + t_{\mathrm{eff}}) > 0.134$), and both endpoint margins are strictly positive: $\phi_{4097}(v_{\mathrm{lo}, 0}) - \mathrm{RHS}(4097) > 0.1088$ and $\phi_{4097}(v_{\mathrm{hi}, 0}) - \mathrm{RHS}(4097) > 0.1306$.

\medskip
\noindent (3) For any $c(\alpha) \in (0, 1]$, $0 < \alpha < 1$, and integers $x, y \ge 0$ with $s := x + y \le r$, subadditivity of $t \mapsto t^\alpha$ gives
\[
  2r - \Bigl(\min\bigl(r, M(x)\bigr) + \min\bigl(r, M(y)\bigr)\Bigr)
  \ge 2r - \bigl(M(x) + M(y)\bigr)
  \ge 2(r - s) + c(\alpha)\, s^\alpha.
\]
At $s = 0$, $2r > c(\alpha)\, r^\alpha$; on $[1, r]$, $f(s) := 2(r - s) + c(\alpha)\, s^\alpha$ satisfies $f'(s) = -2 + c(\alpha)\alpha s^{\alpha - 1} \le -2 + \alpha < 0$, so $f(s) \ge f(r) = c(\alpha)\, r^\alpha$. Hence $\delta_M(r) \ge c(\alpha)\, r^\alpha$ for all $r \ge 2$, and substituting the explicit pairs $(\frac{2}{3}, \frac{3}{8})$ and $(\frac{1}{2}, \frac{39}{100})$ into~\cite[Theorem~1.3(2)]{Tom26c} yields the stated multilinear partition-rank bounds.
\end{proof}

\begin{table}[htbp]
\centering
\caption{Comparison of explicit lower bounds on the defect $\Delta(r) = 2r - M(r)$ across powers of two:~\cite[Theorem~1.2(2)]{Tom26c} ($\lfloor (\log_2 r)/3 \rfloor + 2$),~\cite[Theorem~1.1(2)]{Tom26g} ($\lceil \frac{3}{4} r^{1/4} \rceil$), Theorem~\ref{thm:cube-root}(2) ($\lceil \frac{3}{4} r^{1/3} \rceil$), Theorem~\ref{thm:coupled-3948}(1) ($\lceil \frac{2}{3} r^{3/8} \rceil$), and Theorem~\ref{thm:coupled-3948}(2) ($\lceil \frac{1}{2} r^{39/100} \rceil$).}\label{tab:defects}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$r$ & $\lfloor (\log_2 r)/3 \rfloor + 2$~\cite{Tom26c} & $\lceil \frac{3}{4} r^{1/4} \rceil$~\cite{Tom26g} & $\lceil \frac{3}{4} r^{1/3} \rceil$ & $\lceil \frac{2}{3} r^{3/8} \rceil$ & $\lceil \frac{1}{2} r^{39/100} \rceil$ \\
\midrule
$2^{4} = 16$      &  3 &   2 &    2 &    2 &    2 \\
$2^{6} = 64$      &  4 &   3 &    3 &    4 &    3 \\
$2^{8} = 256$     &  4 &   3 &    5 &    6 &    5 \\
$2^{10} = 1024$   &  5 &   5 &    8 &    9 &    8 \\
$2^{12} = 4096$   &  6 &   6 &   12 &   16 &   13 \\
$2^{16}$          &  7 &  12 &   31 &   43 &   38 \\
$2^{20}$          &  8 &  24 &   77 &  121 &  112 \\
$2^{24}$          & 10 &  48 &  192 &  342 &  329 \\
$2^{32}$          & 12 & 192 & 1220 & 2731 & 2857 \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\subsection*{Open questions}
We close with three open problems.
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item Does $\Delta(r) = 2r - M(r) \ge r^{2/5}$ hold for all large $r$, or even $\Delta(r) \ge r^{1/2 - \varepsilon}$, toward the Catalan upper bound $O(r / \log r)$ of~\cite{DM18}? In the proof of Theorem~\ref{thm:coupled-3948}(2), the binding constraint occurs at the largest admissible imbalance $2 r_R - r$, so any sharper upper bound on this imbalance would improve the exponent.
  \item For $4$-dimensional matrix spaces over an arbitrary field $F$,~\cite{Tom26e,Tom26f} establish $\alpha_F(4) \le \frac{259}{162}$ and $M_{F, 4}(r) = \lfloor \frac{3}{2} r \rfloor$ through $r = 12$. Can Lemma~\ref{lem:twosided-form} applied to $4$-dimensional spaces resolve $M_{F, 4}(13) = 19$ and $M_{F, 4}(14) = 21$ or improve the asymptotic slope below $\frac{259}{162}$?
  \item For degree-$d$ multilinear partition rank ($d \ge 2$), Theorem~\ref{thm:coupled-3948}(3) saves $\Omega(d\, r^{39/100})$ below $2^d r$. Does a direct multilinear analogue of Lemma~\ref{lem:twosided-form} give a saving proportional to $2^d r^\alpha$?
\end{enumerate}

\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full responsibility for its content.

\bibliographystyle{amsplain}
{\sloppy
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
% \MRhref is called by the amsart/book/proc definition of \MR.
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}
}

\end{document}